\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=1.06in,top=1.02in,bottom=1in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{microtype,needspace,fancyhdr,titlesec,xcolor}
\usepackage[unicode,bookmarksopen=false]{hyperref}
\input{glyphtounicode}
\definecolor{ink}{HTML}{173954}
\definecolor{link}{HTML}{105F68}
\definecolor{slate}{HTML}{475D70}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Sharp forward Hölder bounds for centered log-concave densities on the line},
pdfauthor={Joshua Wicoff},
pdfsubject={Proposed solution of the positive-order forward moment comparison in Melbourne et al., Section 3.2},
pdfkeywords={log-concave distributions, sharp moment comparison, uniform distribution, forward Holder inequality}}
\fancypagestyle{first}{\fancyhead{}}

\titleformat{\section}{\color{ink}\Large\bfseries}{\thesection.}{0.48em}{}
\titleformat{\subsection}{\color{ink}\large\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt}{4pt}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{link}PROBABILITY THEORY \enspace / \enspace PROPOSED PROOF}\par
\vspace{4pt}
\noindent{\fontsize{19}{23}\selectfont\bfseries\color{ink}\raggedright
Sharp forward Hölder bounds for centered\\
log-concave densities on the line\par}
\vspace{6pt}
\noindent{\large\bfseries Joshua Wicoff}\quad
{\small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\enspace\textperiodcentered\enspace
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}\par
\noindent{\color{link}\rule{\linewidth}{0.7pt}}\par

{\small\noindent\textbf{Abstract.} We propose a proof that the centered uniform distribution maximizes the ratio \(\|X\|_p/\|X\|_q\) among all centered real log-concave densities for every \(0<p<q<\infty\). This addresses the positive finite orders in the forward Hölder question of Melbourne, Roysdon, Tang and Tkocz. No symmetry assumption is needed. We reduce the problem to exponential densities on bounded intervals. A signed measure with one change of sign then reduces the comparison for all positive orders to a curvature estimate at zero.\par}

\section*{The question and the proposed bound}
For a random variable with mean zero, how large can a lower absolute moment be relative to a higher one? The ordinary moment inequality bounds the ratio of the corresponding moment norms by one. Melbourne, Roysdon, Tang and Tkocz [1, \S3.2] ask for the sharp bound under log-concavity and suggest the uniform distribution for positive orders.

\medskip\noindent\textbf{Theorem.} For \(s>0\) write \(\|X\|_s=(\mathbb E|X|^s)^{1/s}\), with no triangle inequality implied. Let \(X\) range over real random variables of mean zero having a log-concave Lebesgue density. In particular the laws are nondegenerate. For every \(0<p<q<\infty\),
\[
\sup_X \frac{\|X\|_p}{\|X\|_q}=\frac{(1+q)^{1/q}}{(1+p)^{1/p}}.
\]
Every uniform law on \([-b,b]\) with \(b>0\) attains this value by integration. We prove the upper bound. We address exactly the positive finite orders in the forward comparison of Melbourne, Roysdon, Tang and Tkocz [1, \S3.2]. We make no claim about negative or zero orders, infinite order, uniqueness of extremizers or quantitative stability. The reverse comparison, including the variance-normalized question in [1, \S3.1], is a different optimization.

\noindent\textbf{Prior work.} Eskenazis, Nayar and Tkocz [2, published Remark 16, (28)] state a uniform comparison for unimodal random variables. Their proof invokes Lemma 8, which assumes symmetry. In that case one can write \(X=RU\) in law, where \(R>0\) is independent of a uniform variable \(U\) on \([-1,1]\). Then \((1+s)\mathbb E|X|^s=\mathbb E R^s\) and ordinary moment monotonicity applies. Every such mixture is symmetric. Centering alone does not give this representation.

Brazitikos, Tang and Tkocz [5, Remark 3] discuss the uniform optimizer when the lower order is two. We allow asymmetric log-concave densities and all finite positive pairs. A signed measure replaces the positive mixing law in the reduced problem.

\medskip\noindent\textbf{Methodology.} Joshua Wicoff directed the research. OpenAI's ChatGPT and Codex agents identified the question, searched the literature, generated the proof and drafted and typeset this paper. Separate AI reviewers examined the argument and the assembled manuscript. The proof has not been checked by a human or formally verified. No priority claim is made.

\needspace{5\baselineskip}\section{Reduction to exponential densities on intervals}
We give the mean-equality reduction explicitly, following the localization principle of Fradelizi and Guédon [3]. Fix \(R>0\) and restrict to centered log-concave probability measures on \([-R,R]\), allowing also the point mass at zero. This class is weakly compact. Indeed probabilities on the compact interval are weakly compact, centering is closed there, log-concavity is preserved under weak limits and a nondegenerate log-concave probability on the line has a log-concave density [4, Proposition 3.6 and Theorem 2.7].

On this class maximize the continuous functional
\[
J(\mu)=(1+p)\int |x|^p\,d\mu-\left((1+q)\int |x|^q\,d\mu\right)^{p/q}.
\]
It is convex on probabilities since \(p/q<1\). Among the maximizers choose one maximizing \(D(\mu)=\sum_{j=1}^\infty 2^{-j}(\int(x/R)^j\,d\mu)^2\). This functional is continuous by uniform convergence and strictly convex since distinct probabilities on a compact interval differ on some polynomial, by uniform polynomial approximation. The chosen law cannot be the midpoint of two distinct laws in the class. Convexity of \(J\) would force both to maximize \(J\), contradicting strict convexity of \(D\) and the choice of our law.

Suppose the chosen law is nondegenerate with density \(e^{-V}\) on its open interval of positivity. If \(V\) is nonaffine there, its distributional second derivative contains a nonzero finite positive restriction \(\lambda\) to a compact subinterval. Set \(H(x)=\int(x-u)_+\,d\lambda(u)\), and subtract an affine function to obtain \(h\) satisfying \(\int h\,d\mu=\int xh\,d\mu=0\). The system is invertible by positive variance. The function \(h\) is bounded and Lipschitz on \([-R,R]\), with \(h''=\lambda\) on the support interior. For sufficiently small \(\epsilon>0\) we have \(1\pm\epsilon h>0\) and \(\epsilon/(1\pm\epsilon h)\le1\) throughout. In the sense of measures,
\[
(\log(1\pm\epsilon h))''=\frac{\pm\epsilon}{1\pm\epsilon h}\lambda-\frac{\epsilon^2(h')^2}{(1\pm\epsilon h)^2}\,dx\ \le V''.
\]
This identity follows by differentiating the product of the locally bounded-variation derivative \(h'\) and the Lipschitz reciprocal, whose a.e. derivative is the ordinary chain rule derivative. Equivalently one can integrate this product against a compactly supported test derivative and integrate by parts against \(dh'\). Thus each density \((1\pm\epsilon h)e^{-V}\), set to zero off the open interval, is log-concave. They define distinct centered probabilities averaging to \(\mu\), an impossibility. Therefore the maximizing density is log-affine on its interval.

\noindent\textbf{Passage to unbounded support.} The atom and a centered uniform law both give \(J=0\). To obtain \(J\le0\) it remains to handle nonconstant exponential densities on bounded intervals. This suffices for the original problem as well. A log-concave density has at least exponential decay on each unbounded tail by extrapolating a decreasing secant of its log density in that tail direction, which exists by integrability. Condition on \(|X|\le n\) and subtract the conditional mean. The resulting laws have compact support and are centered and log-concave. The means being subtracted tend to zero and boundedness of these means gives an integrable majorant \(C_s(1+|X|^s)\) for each needed power, so the moments converge.

\needspace{5\baselineskip}\section{A single sign change and the zero-order test}
By reflecting and scaling, which preserve the sign of \(J\), take density \(e^{-ax}/Z\) on \([-1,t]\) with \(a>0\). Then \(t>1\) since the mean is zero and the density strictly decreases. The unrestricted shifted exponential on \([-1,\infty)\) has strictly larger mean \(1/a-1\), giving \(a<1\). Define
\[
N=\int_1^t x e^{-ax}\,dx=2\int_0^1 x\sinh(ax)\,dx,\quad T=\int_1^t e^{-ax}\,dx,\quad Z=2\sinh(a)/a+T.
\]
The equality for \(N\) is centering. For \(s\ge0\), let \(M(s)=(1+s)\mathbb E|X|^s\) and \(K=\log M\). Integrating by parts against \(d(r^{s+1})\) on \((0,1)\) and \((1,t)\) separately gives \(ZM(s)=\int r^s\,d\nu(r)\), where
\[
d\nu=-2ar\sinh(ar)\mathbf1_{(0,1)}\,dr+e^a\delta_1+ar e^{-ar}\mathbf1_{(1,t)}\,dr+t e^{-at}\delta_t.
\]
In particular the mass at 1 equals \(2\cosh(a)-e^{-a}\). Write \(y=\log r\), \(m=K'(s)\) and \(d\rho_s=r^s d\nu/(ZM(s))\). This is a signed measure of total mass one. Differentiation is allowed locally about every \(s\ge0\) since the density near zero is \(O(r^2)\) before weighting and \(t<\infty\). Differentiating the logarithm gives \(K''=\int(y-m)^2\,d\rho_s\) and \(K'''=\int(y-m)^3\,d\rho_s\).

\noindent\textbf{The sign test.} At any zero of \(K''\) we therefore have \(K'''=\int(y-m)^2 y\,d\rho_s>0\). Indeed \(y\,d\rho_s\) is a nonnegative measure positive on subintervals of \((0,1)\). Thus if \(K''(0)>0\) there is no first positive zero of \(K''\), since the derivative there would have to be nonpositive. Convexity and \(K(0)=0\) now give \(K(p)/p\le K(q)/q\), equivalent to \(J\le0\).

\needspace{5\baselineskip}\section{Scalar sufficient conditions}
All terminating decimals below denote exact rationals. Set \(P=\nu((1,t])=e^{-a}+T\) by integration, and \(B=Z-P=2\sinh(a)/a-e^{-a}\ge1+a-a^2/6\) by the power series for \(\sinh\) and \(e^{-a}\le1-a+a^2/2\). The first log moment above 1 is
\[
A=\int_{(1,t]} y\,d\nu=\int_1^t(1+\log x)e^{-ax}\,dx,
\]
again by parts. Write \(c=\int_{(0,1)} y\,d\nu\) and \(d=-\int_{(0,1)} y^2\,d\nu\). Expanding the hyperbolic sine and using \(\int_0^1 r^{b-1}(-\log r)^j dr=j!/b^{j+1}\) for \(b>0\) gives
\[
c=\sum_{k\ge0}\frac{2a^{2k+2}}{(2k+1)!(2k+3)^2}\le .24a^2,\qquad d=\sum_{k\ge0}\frac{4a^{2k+2}}{(2k+1)!(2k+3)^3}\le .155a^2.
\]
After dividing by \(a^2\), bound both sums at \(a=1\). For \(c\) the bound is \(2/9+2/(6\cdot25)+(42/41)2/(120\cdot49)\). For \(d\) it is \(4/27+4/(6\cdot125)+(42/41)4/(120\cdot343)\). The ratios from the third term onward are at most \(1/42\).

Cauchy--Schwarz on the positive part above 1 yields \(ZK''(0)\ge A^2/P-d-(A+c)^2/(P+B)\). We will prove
\[
P\le(1+a/4)^{-1},\qquad A\ge .58a. \tag{1}
\]
To check sufficiency, multiply the lower bound by \((P+B)/a^2\). With \(w=A/a\), the result is \(Bw^2/P-2wc/a-(c/a)^2-(P+B)d/a^2\). This increases with \(w\ge .58\) since \(Bw/P\ge .58>.24\ge c/a\). It increases with \(B\) since \(w^2/P\ge .3364>.155\). It decreases with \(P,c,d\). Substitution gives a lower bound
\[
(1+a-a^2/6)(.1814+.0841a)-.2784a-.0576a^2-.155/(1+a/4).
\]
Since \(1/(1+a/4)\le1-a/5\) on \([0,1]\), the last display is at least \(.0264+.0181a-.00374a^2-.01402a^3>0\). It remains to prove (1).

\needspace{5\baselineskip}\section{The upper bound on the positive tail mass}
Regard \(N\) as a function of \(a\) via its integral over \((0,1)\). Its power series is \(\sum_{k\ge0}2a^{2k+1}/((2k+1)!(2k+3))\). At 1 the integral gives \(N(1)=2/e\). Hence
\[
2a/3+a^3/15\le N(a)\le 2a/3+.07a^3,\qquad N(a)\le aN(1). \tag{2}
\]
Indeed \(2/e-2/3<.07\) and all coefficients are positive. In the integral over \((1,t)\) substitute \(u=\int_1^x e^{-az}dz\). Then \(x=1-a^{-1}\log(1-ae^au)\) and \(ae^aT=1-e^{-a(t-1)}<1\). Integrating the first three positive powers in the logarithm expansion gives
\[
N\ge T+e^aT^2/2+ae^{2a}T^3/6+a^2 e^{3a}T^4/12.
\]
Suppose \(T\ge L=(1+a/4)^{-1}-e^{-a}\). Truncating the geometric expansion after its negative cubic term and the exponential expansion after its positive quartic term gives
\[
L\ge .75a-.4375a^2+.151a^3-.042a^4.
\]
Also \(e^{a/2}L\ge .75a-a^2/16\ge11a/16\). Indeed \((1+a/4)e^{a/2}L=2\sinh(a/2)-(a/4)e^{-a/2}\ge .75a+a^2/8+a^3/96\) by \(e^{-a/2}\le1-a/2+a^2/8\). This dominates \((1+a/4)(.75a-a^2/16)\).

Thus the quadratic term is at least \(.28125a^2-.046875a^3\) by squaring. The cubic term in \(T\) is at least \(a(11a/16)^3(1+a/2)/6\ge .054a^4(1+a/2)\), and the quartic term at least \(a^2(11a/16)^4/12\ge .018a^6\). Combining with the bound for \(L\), subtracting the upper bound in (2) and dividing by \(a\) gives
\[
0\ge F(a)=1/12-.15625a+.034a^2+.012a^3+.027a^4+.018a^5.
\]
This is impossible. The polynomial is convex on \([0,1]\). Direct substitution yields \(F(3/4)>.003\) and \(-.011<F'(3/4)<0\). Its tangent there is everywhere at least \(.003-.011/4>0\) on this interval. Hence \(T<L\), proving the first part of (1).

\needspace{5\baselineskip}\section{The lower bound on the first log moment}
Let \(\mu_a\) have density \(xe^{-ax}/N(a)\) on \([1,t]\). Define \(\mu_1\) by the density \(xe^{1-x}/2\) on \([1,\infty)\), with distribution function \(F_1\). Write \(f(x)=(1+\log x)/x\). Then \(A/N(a)=\int f\,d\mu_a\), and \(f\) is decreasing on \([1,\infty)\). On \([1,t]\) the ratio of the densities is at least \(e^{1-a}/a\ge(2-a)/a\), by (2).

Put \(m=a/(2-a)\). Up to \(t\) the distribution function of \(\mu_a\) is at least \(F_1/m\), and past \(t\) it is 1. Consequently it dominates \(\min(F_1/m,1)\), the distribution function of the lowest mass \(m\) of \(\mu_1\), renormalized. For decreasing \(f\) the average under \(\mu_a\) is therefore at least that under this conditional law, for example by integrating \(-f'\) against the distribution functions.

For \(u\ge0\), \(f(1+u)\ge1-.18u\). The difference after multiplying by \(1+u\) vanishes at zero and has derivative \((.18-.46u+.36u^2)/(1+u)>0\) by the negative discriminant. Direct integration gives the mass up to \(x=1+v\) under \(\mu_1\) and the conditional average of \(u=x-1\) there as
\[
F_1(1+v)=1-(v+2)e^{-v}/2,\qquad H(v)=\frac{3-(v^2+3v+3)e^{-v}}{2-(v+2)e^{-v}}.
\]
\noindent\textbf{The first two ranges.} For \(a\le .70\), \(m\le7/13<F_1(2.4)\) and \(H(1.4)<.65\). The conditional average of \(u\) increases with the cutoff, so \(A/a\ge(1-.18\cdot .65)2/3>.58\). For \(.70\le a\le .81\), \(m\le81/119<F_1(2.8)\) and \(H(1.8)<.80\). Now \(A/a\ge(1-.18\cdot .80)(2/3+.70^2/15)>.58\) by (2).

\noindent\textbf{The remaining range.} First bound the full \(\mu_1\) average of \(f\). Integration by parts gives \((1+I)/2\), with \(I=\int_0^\infty e^{-u}/(1+u)\,du\). Let
\[
R(u)=u^4-16u^3+72u^2-96u+24.
\]
This polynomial is orthogonal to all cubics and lower powers against \(e^{-u}du\) on the positive half-line, since \(R(u)e^{-u}\) is the fourth derivative of \(u^4e^{-u}\) and the boundary terms vanish. Division gives \(R(u)/(1+u)=u^3-17u^2+89u-185+209/(1+u)\). Thus
\[
0\le\int_0^\infty\frac{R(u)^2e^{-u}}{1+u}\,du=209(6-34+89-185+209I)=209(-124+209I).
\]
It follows that the full mean exceeds \(.796\). For \(.81\le a<1\), \(m\ge81/119>F_1(2.75)\). On the discarded upper tail \(f\le f(2.75)<.732\). Subtracting its contribution and dividing by \(m\), the retained mean is at least \(.796+.064(1-m)/m\ge .796+.128(1-a)\). Hence (2) gives
\[
A/a\ge(.796+.128(1-a))(2/3+a^2/15)>.58.
\]
Indeed with \(z=1-a\in[0,.19]\) the constant exceeds \(.5837\), the linear coefficient exceeds \(-.0123\) and both higher coefficients are positive. This proves the second part of (1).

\noindent\textbf{Exponential estimates.} For completeness, the elementary exponential comparisons in these bounds can all be verified with \(S_n(x)=\sum_{k=0}^n x^k/k!\). For \(0<x\le2\), \(S_{12}(x)<e^x<S_{12}(x)+(7/6)x^{13}/13!\) by the geometric bound on the omitted terms. In particular \(4.05<e^{1.4}<4.06\), \(6.04<e^{1.8}<6.05\) and \(e^{1.75}<5.76\). For the two conditional means one checks \(1.7(4.06)<9.16-.65(3.4)\) and \(1.4(6.05)<11.64-.80(3.8)\). For the tail bound, \(e^{1.013}>S_5(1.013)>2.75\), so \(1+\log(2.75)<2.013=.732(2.75)\). Also \(e>S_5(1)>2.716\) suffices in (2).

Together \S\S3--5 give \(K''(0)>0\). Section 2 now gives the desired comparison on every reduced interval, and \S1 gives it for all the stated laws. The uniform example proves sharpness. \hfill\(\square\)

\needspace{8\baselineskip}

\end{document}